\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[pdftitle={The minimum sum rate in two-terminal lossy source coding is not computable},
 pdfauthor={Xuyang Peng},colorlinks,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cD}{\mathcal D}
\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}
\newcommand{\cP}{\mathcal P}
\newcommand{\cJ}{\mathcal J}
\newcommand{\RS}{R_{\Sigma}}
\DeclareMathOperator{\Var}{Var}
\title{The minimum sum rate in two-terminal\\lossy source coding is not computable}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Two encoders separately observe a memoryless pair of finite-alphabet sources. One decoder reconstructs both sources under separate expected distortion constraints. We prove that no algorithm can approximate the minimum sum rate to within one bit per source pair, given the joint distribution, the two distortion tables and the targets as rational inputs. This holds with full support, positive targets and finite nonnegative distortions on the respective source alphabets vanishing exactly on the diagonal. The alphabets may vary. Even the set of instances for which the minimum sum rate exceeds a given integer is not recursively enumerable.

The reduction encodes a finite permutation action in the time coordinates of a block code. To force agreement between the two reconstructions using separate distortion tests, we charge the code for reporting entries of a large random table. We then bound the information conveyed about a random sample outside a set chosen using both messages. Rare requests for entire rows give an entropy bound whose error can exceed the length of an ordinary request. By coupling many sparse requests and testing the same edge in two random copies, we recover permutations of the original time coordinates.
\end{abstract}
\tableofcontents

\section{Introduction}

How many bits in total must two encoders send to reconstruct their observations to specified accuracies? Even without a formula for the full rate region, one might try to compute this number by searching block codes of increasing lengths. An exhaustive search gives arbitrarily good upper bounds. We show that there is no algorithm to tell when the search has come within one bit of the optimum.

\subsection{The operational quantity}

Let $(X_i,Y_i)_{i\ge1}$ be independent copies of a pair $(X,Y)$ with law $P_{XY}$ on finite alphabets $\mathcal X,\mathcal Y$. A block code of length $n$ consists of three deterministic maps
\[
 f_X:\mathcal X^n\to\mathcal M_X,\qquad f_Y:\mathcal Y^n\to\mathcal M_Y,\qquad
 g:\mathcal M_X\times\mathcal M_Y\to\mathcal X^n\times\mathcal Y^n .
\]
Write $(\widehat X^n,\widehat Y^n)=g(f_X(X^n),f_Y(Y^n))$. Rates are in bits, with all logarithms to base two. The four costs of a code are
\[
 \frac{\log|\mathcal M_X|}{n},\quad \frac{\log|\mathcal M_Y|}{n},\quad
 \frac1n\sum_{i=1}^n \E d_X(X_i,\widehat X_i),\quad
 \frac1n\sum_{i=1}^n \E d_Y(Y_i,\widehat Y_i).
\]
Take the closure of the set of coordinatewise upper bounds on these costs over all block codes. At distortion targets $D_X,D_Y$ write $\RS$ for the minimum of $R_X+R_Y$ over quadruples $(R_X,R_Y,D_X,D_Y)$ in this closure. Literal transmission provides a finite upper bound, so the minimum exists.

We use the regularity conditions of Chen, Sun and Xu~\cite{CSX}. The joint law has full support, and each distortion is finite, nonnegative and zero precisely on the diagonal. An instance specifies the alphabets, the three tables $P_{XY},d_X,d_Y$ and two strictly positive targets. All numerical entries are exact rationals.

\begin{theorem}\label{th:main}
The set of regular instances and integers $c$ for which $\RS>c$ is not recursively enumerable.
\end{theorem}

\begin{corollary}\label{co:degree}
Approximating $\RS$ to any prescribed positive rational accuracy has the Turing degree of the halting problem. Even an oracle returning an arbitrary rational within one bit of $\RS$ on each input suffices to decide halting.
\end{corollary}

In particular, no algorithm can enumerate lower bounds with supremum $\RS$ on every input. The alphabet sizes grow in the reduction. The question for a fixed pair of binary alphabets with Hamming distortions remains separate.

\subsection{Related results}

For two encoders under logarithmic loss, Courtade and Weissman~\cite{CW} characterize the rate region using probability-valued reproductions. For the regular triples considered here, Chen, Sun and Xu~\cite[Theorem~1]{CSX} prove that the Berger--Tung inner bound and the Wagner--Anantharam outer bound~\cite{WA} coincide when both distortions are below a positive threshold depending on the triple. Our construction varies the triple and imposes no such relation between the targets and the threshold.

Wagner, Kelly and Altu\u{g}~\cite{WKA} gave a counterexample to the general optimality of the Berger--Tung inner bound using common components. Shirani Chaharsooghi, Sahebi and Pradhan~\cite{SSP} use a finite first stage to exploit highly correlated components. The discussion in~\cite{CSX} also reports strict suboptimality of the Berger--Tung minimum sum rate for regular triples. A better coding scheme might still have led to an effective characterization. Theorem~\ref{th:main} rules out every uniformly effective approximation of the operational optimum.

For a single source, Huffmann and Boche~\cite{HB} study the problem of choosing an exact optimizing reproduction channel given computable real parameters. Here the computational task is to estimate the value, with a finite rational description of all the data. In a different two-terminal model, Mergen~\cite[Section~IV]{Mergen} gives an approximation algorithm for the interactive sum rate. There the terminals exchange messages and each reconstructs the other's source using its own observation. Our decoder has only the two messages.

Our proof uses the finite-action tests of Bowen, Chapman, Lubotzky and Vidick~\cite{BCLV} and Bowen, Chapman and Vidick~\cite{BCV}. Related reductions for quantum channels appear in Xiao~\cite{Xiao} and Wang~\cite{Wang}. We use random identifiers together with colors in word tables as in~\cite{Xiao}. Wang~\cite[Appendix~A]{Wang} starts with independent Bernoulli samples and random linear hashes and obtains a matching valid even for sets subsequently chosen using the data. In our problem the initial selections themselves can depend on both arrays.

The interference channel construction in~\cite[Sections~3--4]{IC} uses unions and intersections of masks, Fourier rounding and rigid graphs to match selected positions when the masks are independent of the data. It gives noncomputability for a single channel.

We build on the graphs and conditional description lengths in the author's multiuser channel paper~\cite[Sections~2 and~6]{MC}, which allow the selected positions to depend on the arrays being read. The selection lemma there has a fixed number of positions per time. Its entropy deficit must be small compared with the amount read by a single selection. Here one selection reads a vanishing fraction of the positions and the deficit can exceed the entire length of that selection. We give the matching argument in full, including the passage between the two scales.

\subsection{How two separate distortions enforce a common action}

Think of two arrays $L,R$ of short strings. A code can send the bitwise parities
\[
                  R_z\oplus L_{\pi(z)}
\]
for a bijection $\pi$ between the two sets of positions. If the decoder also learns $R_B$ for a set $B$ of positions, it can recover $L_A$ whenever $\pi(B)=A$. The same parities work in the reverse direction. We need a converse that recovers one such bijection from the performance of an arbitrary code.

Three features of the source solve distinct parts of this problem.
\begin{enumerate}
\item The two reconstructions specify which positions to read. Neither distortion can check agreement with the other reconstruction. We make each output give the entry at its declared index in a large table of independent random strings. There is room in the sum rate for just one such entry per time on average.
\item The second encoder sees long strings. Only the first knows which chunks of them make up $L,R$. The second reconstruction must reveal selected long strings. Once their cost has been charged, we show that the second message conveys very little about the remaining short strings, even though both messages can influence the selection.
\item Rare requests to read entire rows in the reverse direction force $L$ to retain nearly full entropy given the first message. To exploit this estimate we combine sparse requests into nearly disjoint families. A permutation obtained from their unions must work on individual requests. Each request selects two random copies in a row. The constraint that exactly two copies arrive in every row then forces a permutation of rows.
\end{enumerate}
Section~\ref{sec:tests} specifies the requests. Section~\ref{sec:source} constructs the source and the code from an action. Sections~\ref{sec:entropy}--\ref{sec:rows} prove the converse, and Section~\ref{sec:end} gives the computability argument.

\section{Finite actions and requests}\label{sec:tests}

\subsection{The computational input}

Write $[h]=\{1,\ldots,h\}$. A test consists of a nonempty finite set $S$ of generators, a finite set $\cD$ of reduced words in the free group on $S$, and a Boolean predicate $P$ on bits indexed by $\cD$. Permutations $\rho_s$, $s\in S$, of a nonempty finite set $I$ define a left action, so $\rho(uv)=\rho(u)\rho(v)$. A point $i$ passes if
\begin{equation}\label{eq:test}
       P\big((\ind_{\rho(w)i=i})_{w\in\cD}\big)=1.
\end{equation}

\begin{lemma}[Finite-action gap, cf.~{\cite[Lemma~2.1]{MC}}]\label{lem:gap}
One can effectively associate a test to a Turing machine. If the machine halts, some finite action passes everywhere. Otherwise there is a $\gamma>0$, depending on the machine, such that every finite action fails on at least a fraction $\gamma$ of its points.
\end{lemma}
\begin{proof}
The tailored game of~\cite[Theorem~2.31]{BCV} has a perfect $Z$-aligned permutation strategy commuting along edges in the halting case. In the other case the synchronous quantum value is at most $1/2$. Expand the bounded random tapes of the sampler to list the supported question pairs with their weights. If the maximum answer length is zero, we can evaluate the game directly and take a constant predicate.

We arrange that the two questions on an edge have disjoint sets of answer bits, as in~\cite[Section~2.1]{IC}. On a repeated question $(x,x)$ a synchronous strategy gives the same answer twice. Put the resulting unary test on $(x,d_x)$ with the same weight and a fresh question $d_x$ having only the empty answer. In a two-answer description substitute the same readable bits twice and add the two coefficient vectors of each parity check modulo two, keeping its constant term once. A check already written on one answer is used once. The empty answer has projection equal to the identity, so this preserves every synchronous success probability and the perfect permutation strategy condition. If both orientations of a pair occur, combine the predicates by conjunction with the weights added. The trace formula for synchronous correlations is invariant under exchanging questions and answers together. Hence this preserves perfection and can only decrease the value.

For positive maximum answer length use the associated subgroup test of~\cite[Definition~7.1 and Theorem~7.3]{BCLV}. Its finitely described strategies sample the stabilizer of a uniform point in a finite action. Completeness gives such a strategy with perfect success in the halting case. If the success probabilities approached one in the other case, soundness for this fixed game would give synchronous quantum strategies of value approaching one. This proves a positive gap. Take the union of all queried words and require every positive-probability challenge to pass. This conjunction preserves perfection and can only decrease success. Membership in a point stabilizer gives exactly the bits in~\eqref{eq:test}.
\end{proof}

Fix a test. For each power of two $q\ge2$ we will have a family of source problems indexed by a growing number $M$ of copies, with an integer threshold $c$ for each problem. A perfect action will give $\RS\le c$ throughout. In the converse, at fixed $q$, the inequalities $\RS\le c$ throughout will give actions with failure fraction at most
\begin{equation}\label{eq:goal}
             \frac1q\sum_{w\in\cD}(|w|+1)+o(1)
             \qquad (M\to\infty).
\end{equation}
This order of limits lets us use Lemma~\ref{lem:gap} without computing $\gamma$.

\subsection{Labels and graphs}

Let $a=|S|$, let $e$ be the empty word, and put $d=\max(\{0\}\cup\{|w|:w\in\cD\})$. Write $\mathcal W_t$ for the words of length at most $t$. Products of words are always reduced. A label consists of an identifier in $[q]$ and a color in $[c_0]$, where $c_0=2|\cD|+1$. A record is a list of labels indexed by $\mathcal W_d$.

For each type $s\in S$ we need a graph $G_s$ on a separate set $J_s$ of $2g$ vertices. Edges of $G_s$ will be used to identify positions. Additional edges, one per record $v$, form a matching $b_s(v)$ disjoint from the graph. Write $G_s^+$ for the augmented graph. We recall the construction of~\cite[Section~6]{MC}.

Number the types $1,\ldots,a$. Choose a power of two $g\ge16$ larger than $2a+7$ and at least twice the number of records. For type $j$, delete from $K_{g,g}$ a spanning tree with one branch point and three arms of lengths
\[
                      2,\qquad 2j+4,\qquad 2g-7-2j .
\]
Their lengths sum to $2g-1$ and exactly one is odd, giving the required bipartition. In the second part add the square of a cycle on its $g$ vertices with one edge removed from the square. There are now $(g-1)^2+2g-1=g^2$ edges. Use the first part for the additional matching.

\begin{lemma}\label{lem:rigid}
Each $G_s$ is connected. An injective edge-preserving map $G_s\to G_{s'}^+$ forces $s=s'$ and fixes every vertex under the given identification of copies.
\end{lemma}
\begin{proof}
The remaining cross graph has minimum degree at least $g-3$, so any two same-part vertices have at least $g-6$ common neighbors. This proves connectedness. Opposite-part vertices in the target have at most five common neighbors, by the two internal degree bounds $1,4$. Hence the map respects the parts up to interchange. It is bijective and the numbers of cross edges agree, so it identifies the deleted trees. The three distinct arm lengths determine the type and give a trivial automorphism group.
\end{proof}

\subsection{Which strings are requested}

A basic tag is
\[
       \tau=(u,f,(h_s)_{s\in S}),\qquad u,f\in[q],\quad h_s\in \mathcal E(G_s).
\]
Here $\mathcal E(G_s)$ is the edge set. Let $h$ be the number of basic tags. A table specifies $(\tau_w,c_w)$ for $w\in \mathcal W_{d+1}$, with $c_w\in[c_0]$. Put $v_w=(u(\tau_w),c_w)$. The table is legal if
\begin{equation}\label{eq:legal}
                 P\big((\ind_{v_w=v_e})_{w\in\cD}\big)=1.
\end{equation}
Each type $s$ has a left edge selected by the following rule.
\[
 \begin{cases}
   h_s(\tau_e) & \text{if }f(\tau_e)=1\quad\text{(anchor)},\\
   b_s((v_w)_{w\in \mathcal W_d}) & \text{otherwise}\quad\text{(data)} .
 \end{cases}
\]
The right edge of type $s$ uses the same rule applied to $(\tau_{ws},c_{ws})_{w\in \mathcal W_d}$. Thus its mode is determined by $\tau_s$. Equality of a data edge and another selected edge of the same type identifies both records.

At each time each side has $M$ copies of every graph. Take $M$ a power of eight, $M\ge8$. Put
\[
 r=2ga,\qquad N=rM,\qquad k=4a,\qquad
 \Omega=[n]\times[M]\times\bigsqcup_{s\in S}J_s .
\]
An element of $\Omega$ is a slot in a block of $n$ times. Each side has $N$ slots per time. A row of type $s$ at time $i$ consists of all $2gM$ slots of that time and type.

A tag $T$ consists of the root basic tag $\tau_e$ and one unordered pair of distinct copy numbers for each type. A report index $C\in\cC$ specifies
\begin{itemize}
\item the table and the left pairs of copies, hence the tag $T(C)$,
\item one more unordered pair of distinct copies per type for the right side,
\item two sets of types $E(C),F(C)\subseteq S$.
\end{itemize}
All choices, including illegal tables, belong to $\cC$. At fixed test and $q$ we have $\log|\cC|=O(\log M)$. The left mask $A$ selects the two endpoints of each left edge in both of its designated copies. The right mask $B$ does the same on the right. Each selects $k$ slots per time. A set of types also denotes the mask selecting the entire corresponding rows. Thus $E(C)$ will request full right rows and $F(C)$ full left rows. We use the same notation for block sequences and read all subarrays in fixed orders.

\begin{lemma}\label{lem:fill}
Suppose an action on $[n]$ passes everywhere. For arbitrary tags $T_i$ and sets $E_i$ one can choose legal tables and indices realizing these inputs, so that the bijection from right to left given by
\begin{equation}\label{eq:pi}
       \pi(i,b,j)=(\rho_s i,b,j)\quad(j\in J_s)
\end{equation}
satisfies $\pi(B)=A$ and $\pi(E)=F$.
\end{lemma}
\begin{proof}
Color the points by $\chi:[n]\to[c_0]$ separating $i$ from $\rho(w)i$ whenever distinct for $w\in\cD$. The undirected constraint graph has maximum degree at most $2|\cD|$. In the table at $i$ put the basic tag and color of $\rho(w)i$ at word $w$. The colors ensure~\eqref{eq:legal} even if identifiers coincide. Since $\rho(ws)i=\rho(w)\rho_s i$, the right edge at $i$ is the left edge at $\rho_s i$ in type $s$. Copy its pair as well. Finally set $s\in F_{\rho_s i}$ exactly when $s\in E_i$.
\end{proof}

In particular, absence of a legal table is a decidable certificate of nonhalting. Whenever a legal table exists, there is one for every prescribed root basic tag. Permute the identifiers globally and choose the remaining root fields freely.

\section{A regular source and a code from a perfect action}\label{sec:source}

Assume there is a legal table. We use the powers $M=8^j$ with $j\ge1$ and $M\ge r$. Set
\[
 p=M^{-1/3},\qquad m=M^4,\qquad \ell=m^2,\qquad
 w_*=m^4\ell,\qquad b_0=k+pN .
\]
An ordinary request reads $k$ slots on each side. A request for full rows will read $pN$ slots on average, much more than $k$ but a vanishing fraction of $N$. Short strings have $\ell$ bits, long strings $m\ell$ bits. The still larger length $w_*$ will force agreement on the report index.

\subsection{Source letters}

First draw the following objects independently at one time.
\begin{itemize}
\item A uniform tag $T$ and a set $E$ containing each type independently with probability $p$.
\item A table $W$ of independent uniform $w_*$-bit strings $W[C]$, $C\in\cC$.
\item Two arrays $G=(G^L,G^R)$ of independent uniform long strings, one per slot on each side.
\item Selectors $D$ consisting of $m$ independent uniform elements of $[m]$ per slot on each side, independent across slots.
\end{itemize}
Divide each long string into $m$ groups of $m$ chunks of $m$ bits each. Take from each group the chunk specified by its selector and concatenate the $m$ chunks. Denote the resulting short arrays by $Z=(L,R)$. The original letters are
\[
                    X=(D,L,R,W),\qquad Y=(T,E,G,W).
\]
Only the first encoder sees $D$. A decoder learning $D$ and some long strings can produce the corresponding short strings.

For each source enlarge the alphabet of original letters by a disjoint alphabet of reports. A report on either side gives an index $C$ and a proposed value of $W[C]$. It also gives the strings indicated below.
\begin{center}
\begin{tabular}{ccl}
Report & Strings & Further requirements for validity\\[2pt]\hline
$X$ & $L_A,\ R_{E(C)}$ & none\\
$Y$ & $G^R_B,\ G^L_{F(C)}$ & legal table, $T(C)=T$, $E(C)=E$
\end{tabular}
\end{center}
Validity always requires the proposed table entry and all the indicated strings to be correct for the original input on that side, with masks read from the report. Every syntactically possible report belongs to the respective alphabet. Each validity test uses just one source letter and its own reproduction.

\subsection{Distortions and threshold}

For original inputs and report outputs the distortions are
\begin{equation}\label{eq:cost}
 d_X=m^{-6}+m^{10}\ind_{\rm invalid},\qquad
 d_Y=m^{-6}+a-|F(C)|+m^{10}\ind_{\rm invalid}.
\end{equation}
Here $|F(C)|$ counts types. On each enlarged alphabet put zero on the diagonal and $m^{10}+a+1$ on all pairs still unspecified. Take
\[
                  D_X=1,\qquad D_Y=a(1-p)+m^{-5}.
\]
The second target encourages the code to request at least $ap$ full left rows per time on average. The cost of sending the long strings will prevent it from requesting many more.

Independently at each time, with probability $\beta=m^{-30}$ replace the original pair by a uniformly random pair from the product of the enlarged alphabets. This defines the actual full-support source. The resulting instance is regular and rational. In particular, shared data in the original letters need agree only on unreplaced pairs.

Use the integer threshold
\begin{equation}\label{eq:rate}
     c=w_*+b_0m\ell+N\ell+2Nm\log m+\lceil\log|\cC|\rceil+4 .
\end{equation}
Indeed $pN$ is integral. The last three terms total $o(\ell)$ for each fixed test and $q$. The three leading terms pay for one table entry, the requested long strings and one short string per pair of matched slots.

\begin{proposition}\label{prop:yes}
A perfect finite action gives $\RS\le c$ for every instance just constructed.
\end{proposition}
\begin{proof}
Use disjoint repeats of the action. Each encoder replaces any report in its input by a fixed original letter. The first sends $D$ and the $N$ parities per time
\[
                  R_z\oplus L_{\pi(z)}\qquad (z\in\Omega)
\]
with $\pi$ from~\eqref{eq:pi}. The second forms the indices by Lemma~\ref{lem:fill} from its observed tags and sets $E$. It sends the indices, the entries $W[C]$ and the long strings in its reports.

The total number of flagged types in $F$ equals that in the observed $E$. Thus the mean length of the long strings per time is at most $(b_0+\beta N)m\ell<b_0m\ell+1$, since $N\le M^2$. Allocate $n(b_0m\ell+2)$ bits, pad and use one overflow bit. The repeats are independent at each fixed instance, so the overflow probability tends to zero. The two fixed message lengths fit~\eqref{eq:rate}.

Without replacements or overflow, the decoder reads $R_B,L_F$ using the selectors and long strings. The parities then give $L_A,R_E$ since $\pi(B)=A$ and $\pi(E)=F$. Both reports are valid.

With replacements, the mask identities still hold for the entire word seen by the second encoder. For validity at time $i$ it suffices, outside overflow, that $i$ and all $\rho_s^{\pm1}i$ be unreplaced. These times contain the table entry and the two ends of every parity needed at $i$. The expected exceptional fraction is at most $(1+2a)\beta$. The mean number of flagged types per time differs from $ap$ by at most $a\beta$. The excess over zero for $X$ and over $a(1-p)$ for $Y$ is therefore bounded on average, apart from a vanishing overflow cost, by
\[
             m^{-6}+a\beta+(1+2a)\beta(m^{10}+a+1)<m^{-5},
\]
using $a\le M$ and $M\ge8$. This proves the assertion.
\end{proof}

\section{Entropy bounds for the two messages}\label{sec:entropy}

Fix the test and $q$. Suppose $\RS\le c$ for all the indicated $M$. For each $M$, choose a code whose sum rate and two distortions exceed their respective bounds by at most $m^{-10}$. The closure in the definition permits this simultaneous choice. Repeat the code to make $n\ge\ell$. All asymptotics below are for $M\to\infty$ with no upper bound on $n$.

Draw the original block and independently draw $Q$, the list of replacement locations and new letters. Apply the code to the resulting block. Use block notation throughout, and put $\Lambda=(W,Q)$. Denote the two messages by $U,V$. With the functions induced by the code and the replacements,
\[
              U=U(\Lambda,D,Z),\qquad V=V(\Lambda,T,E,G).
\]
All conditional entropy arguments concern this joint law. The encoders themselves see only their respective actual inputs.

We first show that almost all the reports agree on an index. We then isolate the part of the second message useful to the first reconstruction. This will yield a statement involving just the short arrays and masks, Proposition~\ref{prop:short} below.

\subsection{From two reports to one index}

Convert any original-letter output into a report valid for that output taken as input. Do this deterministically, choosing $F(C)=S$ on the $Y$ side. Legal tables for all root tags exist. On an unreplaced input the converted costs in~\eqref{eq:cost} with $m^{-6}$ omitted are bounded above by the actual costs. Indeed a correct literal reproduction converts to cost zero, and an incorrect one already costs more than any report. Evaluating the converted reports against the original letters at replaced times adds at most $(m^{10}+a)\beta$ to each average bound.

Consequently on each side the expected fraction of invalid reports is $O(m^{-10})$. Also the mean count of types declared in $F$ per time is at least $ap-O(m^{-5})$. Use $C,A,B,F$ from the converted $Y$-reports henceforth, and $T,E$ from the original inputs. In particular $E$ can differ from the declared set. Let $J$ be the two-sided mask with $B$ on the right and $F$ on the left. Write $G_J=(G^R_B,G^L_F)$, $Z_J=(R_B,L_F)$ and $b=\E|J|/n$. We have
\begin{equation}\label{eq:b}
           b\ge b_0-O(Nm^{-5}),\qquad H(C)=O(n\log M).
\end{equation}

Let $\eta$ be the expected fraction of times with two valid reports declaring distinct indices. Given $(U,V)$ and two validity bits per time, we can read one entry of $W$ whenever the $Y$-report is valid, and another at times counted by $\eta$. Describe all other entries literally. Since $W$ is uniform and independent of $Q$,
\[
 I(U,V;W\mid Q)\ \ge\ nw_*\big(1+\eta-O(m^{-10})\big)-2n.
\]
This description works for indices chosen using $W$ itself. Subtract from the bound on $H(U,V\mid Q)$ supplied by the sum rate. Since $w_*m^{-10}=o(\ell)$, we obtain
\begin{equation}\label{eq:joint}
 H(U,V\mid\Lambda)+nw_*\eta\le n(b_0m+N)\ell+o(n\ell).
\end{equation}
In particular $\eta=O(N/m^3)$. The reports now yield
\begin{align}
 H(G_J\mid U,V,C)&=o(n\ell),\label{eq:long}\\
 H(L_A,R_E\mid U,V,C,T,E)&=o(n\ell).\label{eq:short}
\end{align}
For~\eqref{eq:long} send a flag per time and supply missing long strings at cost $O(nm^{-10}Nm\ell)$. For~\eqref{eq:short} the $X$-report gives the desired strings whenever both reports are valid and agree. Correcting exceptions costs $O(n)+O(n(m^{-10}+\eta)N\ell)=o(n\ell)$.

\subsection{Sampling outside an adaptively chosen mask}

Two elementary estimates will be useful. First, for an array $Z_1,\ldots,Z_t$ with side information $Y_0$, let an independent mask $I$ include each coordinate with probability $\theta$. Then
\begin{equation}\label{eq:sample}
             H(Z_I\mid Y_0,I)\ge\theta H(Z_1,\ldots,Z_t\mid Y_0).
\end{equation}
Use the chain rule in a fixed order and condition each included coordinate on all earlier coordinates. The inclusions need not be mutually independent.

Second, a word $X_0$ of length $t$ over $u$ symbols can be coupled with a uniform word $X_0'$ independent of $Y_0$ so that
\begin{equation}\label{eq:couple}
 \E d_{\rm Ham}(X_0,X_0')
 \le \sqrt{t(\ln 2)\big(t\log u-H(X_0\mid Y_0)\big)/2}.
\end{equation}
At each step, given $Y_0$ and both pasts, couple the next original letter with its law given $Y_0$ and the original past to a uniform letter by maximal coupling. The new ideal letter is uniform conditional on the history. By Pinsker's inequality, if the conditional letter law has entropy $\log u-\delta$, the mismatch probability is at most $\sqrt{(\ln 2)\delta/2}$. Sum using Cauchy--Schwarz and the chain rule.

\begin{lemma}\label{lem:adaptive}
With $\cP=(\Lambda,T,E,C,V)$ and the complement taken among all $2nN$ slots,
\begin{equation}\label{eq:unselected}
        H(Z_{J^c}\mid\cP,G_J,D)\ge (2N-b)n\ell-o(n\ell).
\end{equation}
\end{lemma}
\begin{proof}
Although $D$ is independent of $(\Lambda,T,E,V,G)$, the mask is read from $C$, which can depend on $U$ as well. Thus we first replace the selectors and then account for the changes. The entropy deficit of $D$ given $(\cP,G)$ is at most $H(C)$. Apply~\eqref{eq:couple} to the $2nNm$ selectors to obtain $D'$ uniform independently of $(\cP,G)$ with $O(n\sqrt{Nm\log M})$ expected mismatches. Let $Z'$ be the sample using $D'$.

Given $(\cP,G_J)$, the positions left to sample are known. Each of their chunks is read with probability $1/m$. Thus~\eqref{eq:sample} gives
\[
 H(Z'_{J^c}\mid\cP,G_J,D')\ge m^{-1}H(G_{J^c}\mid\cP,G_J).
\]
To bound the last entropy, charge $V,C$ first and then charge the additional cost of specifying $G_J$. By~\eqref{eq:long} the latter is at most $H(U\mid V,\Lambda)+o(n\ell)$. Explicitly,
\begin{align*}
 H(G_{J^c}\mid\cP,G_J)
 &=H(G\mid\cP)-H(G_J\mid\cP)\\
 &\ge 2nNm\ell-H(V\mid\Lambda)-H(C)-H(U\mid V,\Lambda)-o(n\ell)\\
 &\ge 2nNm\ell-n(b_0m+N)\ell-o(n\ell).
\end{align*}
Here $G$ is independent of $(\Lambda,T,E)$ and the last line uses~\eqref{eq:joint}. Charging the full literal length of $G_J$ in addition to $V$ would count the same information twice. After division by $m$,~\eqref{eq:b} and $N/m=o(1)$ give the desired lower bound for the new sample.

To transfer it back, one can describe $Z'_{J^c}$ by giving both selectors, the original sample and the new chunks at every changed selector. The positions are known from $D,D'$. Beyond $H(Z_{J^c}\mid\cP,G_J,D)$ this costs at most
\[
             O(nNm\log m)+O(nm\sqrt{Nm\log M})=o(n\ell),
\]
since $N=rM$, $m=M^4$, $\ell=m^2$. This proves~\eqref{eq:unselected}.
\end{proof}

\subsection{Separating the two message costs}

The first message can account for only about one short string per selected long string. Indeed $U$ is determined by $(Z,D,\Lambda)$, and $Z_J$ is determined by $(G_J,D,C)$. Hence
\begin{align*}
 I(U;G_J\mid\cP,D)&\le I(Z;G_J\mid\cP,D)\\
 &= H(Z\mid\cP,D)-H(Z_{J^c}\mid\cP,G_J,D)
 \le nb\ell+o(n\ell).
\end{align*}
By~\eqref{eq:long}, $H(G_J\mid\cP,D)\le nb\ell+o(n\ell)$. Before giving $V$, we have
\[
 H(G_J\mid\Lambda,T,E,C,D)\ge nbm\ell-H(C)
\]
by completing $G$ with the unselected strings literally. Taking the difference yields
\begin{equation}\label{eq:v}
                  H(V\mid\Lambda)\ge nb(m-1)\ell-o(n\ell).
\end{equation}
Together~\eqref{eq:b}, \eqref{eq:joint} and~\eqref{eq:v} imply
\begin{equation}\label{eq:bupper}
 b=b_0+O(N/m),\qquad H(U\mid V,\Lambda)\le n(N+b_0)\ell+o(n\ell).
\end{equation}
For the second inequality the possible shortfall $b_0-b$ costs at most $O(Nm^{-4})=o(1)$ after multiplication by $m-1$.

To control the correlation of the messages, apply~\eqref{eq:sample} before specifying any mask. The original selectors are independent of $(G,V,\Lambda)$. Since $G$ is uniform given $\Lambda$,
\begin{align*}
 I(U;V\mid\Lambda,D)
 &\le H(Z\mid\Lambda,D)-H(Z\mid\Lambda,D,V)\\
 &\le m^{-1}\big(H(G\mid\Lambda)-H(G\mid\Lambda,V)\big)
 \le m^{-1}H(V\mid\Lambda).
\end{align*}
Adding this to the conditional bound in~\eqref{eq:bupper} and using~\eqref{eq:joint} gives
\begin{equation}\label{eq:u}
             H(U\mid\Lambda,D)\le n(N+2b_0)\ell+o(n\ell).
\end{equation}

For the first reconstruction we can now replace the second message by the selected short strings. Put $\cS_0=(\Lambda,D,U)$. We claim
\begin{equation}\label{eq:replace}
          H(L_A,R_E\mid\cS_0,T,E,C,R_B,L_F)=o(n\ell).
\end{equation}
Indeed, with $\cJ=(\Lambda,D,T,E,C,Z_J)$, the entropy $H(Z\mid\cJ)$ is at most $(2N-b)n\ell$ by literal length. By Lemma~\ref{lem:adaptive}, $H(Z\mid\cJ,V)$ is at least this large up to $o(n\ell)$, even if we give $G_J$ as well. Therefore
\[
 I(Z;V\mid\cJ,U)\le I(Z;V\mid\cJ)=o(n\ell),
\]
where the inequality holds because $U$ is a function of $Z$ and the given data. The desired strings are functions of $Z$ and $\cJ$. Use data processing and~\eqref{eq:short} to get~\eqref{eq:replace}.

\subsection{What the full rows force}

\begin{proposition}\label{prop:short}
For $\cS=(\cS_0,F,L_F)$ we have
\begin{align}
 H(L\mid\cS)&\ge nN\ell-o(nN\ell),\label{eq:fullL}\\
 H(L_A\mid\cS,R_B)&=o(n\ell),\label{eq:read}\\
 H(T\mid\cS,L,R)&\ge H(T)-o(n).\label{eq:tag}
\end{align}
The expected number of times with $T(C)\ne T$ or an illegal table is $o(n)$.
\end{proposition}
\begin{proof}
The input $E$ is independent of $(\cS_0,L,R,T)$ and includes each right slot with probability $p$. Therefore
\[
 pH(R\mid\cS_0,L)\le H(R_E\mid\cS_0,L,T,E)
                 \le nk\ell+o(n\ell).
\]
The first bound is~\eqref{eq:sample}. For the second give $C$ and $R_B$ literally and use~\eqref{eq:replace}, since all of $L$ is given. As $k/p=o(N)$, this leaves only $o(nN\ell)$ bits of uncertainty in $R$ given $L,\cS_0$. On the other hand $L,R$ are independent uniform arrays given $\Lambda,D$. By~\eqref{eq:u},
\[
 H(L\mid\cS_0)\ge 2nN\ell-H(U\mid\Lambda,D)-H(R\mid\cS_0,L)
                    \ge nN\ell-o(nN\ell),
\]
using $b_0=o(N)$.

By~\eqref{eq:bupper} the mean proportion of flagged left rows is $(b-k)/N=p+O(1/m)$. Concavity of binary entropy gives $H(F)=o(n)$ for the $na$ flag bits. Revealing $L_F$ costs at most $n(b-k)\ell=o(nN\ell)$ given $F$. This proves~\eqref{eq:fullL}. In~\eqref{eq:replace} the words $T,E,C$ together cost only $O(n\log M)$ bits, giving~\eqref{eq:read}. Finally $T$ is independent of $(\cS_0,L,R)$, and given $L$ it suffices to send $F$ to specify $(F,L_F)$. This proves~\eqref{eq:tag}. The last assertion follows from validity of the second report except on an expected $O(nm^{-10})$ times.
\end{proof}

\section{Matching sparse requests}\label{sec:match}

The factor $N$ in the error of~\eqref{eq:fullL} prevents a direct comparison with a list of just $nk$ strings. We will use the entropy deficit of $L$ only after combining many lists. In this section we work solely with the conclusions of Proposition~\ref{prop:short} and the selection rule.

\subsection{Coupled experiments and a reverse entropy estimate}

Given $(\cS,L,R)$, call a conditional draw of $(C,T)$ an experiment. By~\eqref{eq:tag} and~\eqref{eq:couple} we can adjoin an ideal word $\widehat T$ of independent uniform tags independent of $(\cS,L,R)$ with $\E d_{\rm Ham}(T,\widehat T)=o(n)$. Call a time bad if its declared tag differs from the ideal tag or the table is illegal. The mean number of bad times is $o(n)$. We can generate $\widehat T$ first and then use the conditional law of $(C,T)$ given it and the arrays and side information. In particular we can couple several experiments by specifying any joint law of their ideal words with the required individual marginals.

A batch consists of $M/2$ experiments on the same arrays. At each time and type take an independent uniform ordering of $[M]$. Assign consecutive pairs to the successive experiments as their ideal left pairs. Use independent uniform basic tags at each time in each experiment. The ideal pairs make the left selections disjoint regardless of the unspecified fields in the reports. With the actual masks $A_t$ in the batch, the expected number of excess incidences is
\begin{equation}\label{eq:excess}
 \E\left(\sum_t |A_t|-\left|\bigcup_t A_t\right|\right)=o(nM).
\end{equation}
Indeed at most $k$ incidences per bad time need to be removed.

Give the left masks of a batch, the selected lists, and the strings outside their union. The masks cost $O(nM\log M)$ bits by listing the selected slots within each time. Thus
\[
 H(L\mid\cS)\le O(nM\log M)+\frac M2 H(L_A\mid\cS)
             +\big(nN-nkM/2+o(nM)\big)\ell ,
\]
using equal individual marginals. By~\eqref{eq:fullL} we get $H(L_A\mid\cS)\ge nk\ell-o(n\ell)$. Since $H(R_B\mid\cS)\le nk\ell$, the chain rule and~\eqref{eq:read} give
\begin{equation}\label{eq:both}
        H(L_A\mid\cS,R_B)+H(R_B\mid\cS,L_A)=o(n\ell).
\end{equation}

\subsection{Fixing the arrays}

We seek one permutation for many different experiments. To compare their outputs even when the masks depend on the data, we pass to description lengths for fixed arrays as in~\cite[Section~6]{MC}.

Use plain conditional program length $K(x\mid y)$ on a fixed universal machine. Supply as common auxiliary input the parameters, the ordering conventions, the realized $\cS$, and two fixed families of conditional prefix codes for~\eqref{eq:both}, indexed by the conditioning values. The code tables are chosen from the joint law before sampling. They can be arbitrarily large. Write $K(x)$ when only the common input is given.

We recall two facts with errors uniform in the auxiliary input. For strings of length polynomial in $n$, expected program length is at least the corresponding conditional entropy minus $O(\log n)$. Indeed send the length and bits of a shortest program, whose length is bounded using a literal description. Also
\begin{equation}\label{eq:chain}
             K(x,y)=K(x)+K(y\mid x)+O(\log n),
\end{equation}
with any extra common conditioning allowed. Concatenating programs with lengths gives one direction. For the other, dovetail all programs of length at most $b=K(x,y)$ and enumerate their distinct output pairs. If the fiber at $x$ has size in $[2^j,2^{j+1})$, describe $x$ by its index among first coordinates reaching $2^j$ different outputs, of which there are fewer than $2^{b+1-j}$. Describe $y$ given $x$ by its index in that fiber. Giving $b,j$ and lengths costs $O(\log n)$. This proves~\eqref{eq:chain}. Here the arrays under discussion have polynomial length since $n\ge\ell=M^8$.

For $H=L,R$ set $\Delta_H=(nN\ell-K(H))_+$. For two subsets $I,J'$ of $\Omega$ put
\[
             \delta(I,J')=K(L_I\mid R_{J'})+K(R_{J'}\mid L_I).
\]
The literal upper bound and~\eqref{eq:fullL} give $\E\Delta_L=o(nM\ell)$, since $N=rM$ with fixed $r$. The supplied codes have mean lengths at most the corresponding entropies plus one, so~\eqref{eq:both} gives $\E\delta(A,B)=o(n\ell)$. Fix a realization of $(\cS,L,R)$ for each $M$ such that
\begin{equation}\label{eq:fixed}
     \Delta_L=o(nM\ell),\qquad
     \E\delta(A,B)=o(n\ell),\qquad
     \E\,\#\{\text{bad times}\}=o(n)
\end{equation}
in the remaining conditional experiment. To do this minimize the sum of these three nonnegative quantities divided respectively by $nM\ell,n\ell,n$. The arrays themselves are never added to the common input. The conditional law of the ideal word is still uniform.

For any subfamily of a batch denote the two unions by $A^\cup,B^\cup$. We have
\begin{equation}\label{eq:batch}
                      \E\delta(A^\cup,B^\cup)=o(nM\ell)
\end{equation}
uniformly in the subfamily. To go from one union to the other, list all masks and the subfamily, extract each required list, run the separate programs, and merge the results. The overhead is $O(nM\log M+M\log n)$, and the sum of program lengths is bounded by that for the entire batch. In particular the estimate permits a subfamily chosen after looking at the batch.

We also need $\Delta_R=o(nM\ell)$. Couple $h$ batches using the same copy orderings. At each time and pair position use a fresh uniform permutation of the $h$ basic tags across batches. In the ideal selections the anchor edges cover every vertex of every copy. Thus only an expected $o(nM)$ slots can be missed. Given $R$, use~\eqref{eq:batch} for each whole batch to recover the left lists, sending the masks and missing bits as well. Some realization costs $o(nM\ell)$ bits, so $K(L)\le K(R)+o(nM\ell)$, as required.

\subsection{Taking intersections after forming unions}

For the rest of this section call a pair of sets close if its $\delta$ is $o(nM\ell)$, using the same bound in expectation for random pairs. Unions of a fixed number of close pairs remain close by sending the masks as bit vectors at cost $O(nM)$ and merging lists. Intersections have the same property. The following estimate explains why we took batch unions first.

For either array $H$ and arbitrary sets $I_1,I_2$,
\begin{equation}\label{eq:inter}
 K(x\mid H_{I_1\cap I_2})
 \le K(x\mid H_{I_1})+K(x\mid H_{I_2})+\Delta_H+O(nM)
\end{equation}
for the polynomial length strings in question. Write $z$ for the common list and $z_1,z_2$ for the disjoint remainders. By~\eqref{eq:chain},
\begin{align*}
 K(x\mid z)\le {}&K(x\mid z,z_1)+K(x\mid z,z_2)\\
                 &+K(z_1\mid z)+K(z_2\mid z)-K(z_1,z_2\mid z)+O(\log n).
\end{align*}
Indeed expand $K(x,z_i\mid z)$ in both orders, use subadditivity given $(z,x)$ and drop the nonnegative term $K(x\mid z,z_1,z_2)$. The separate costs of $z_i$ are at most their bit lengths up to logarithmic overhead. Their joint cost given $z$ is at least the sum of those lengths minus $\Delta_H+O(nM)$, since we can complete $H$ with masks and literal bits. Repacking the lists with the two masks proves~\eqref{eq:inter}.

For two close pairs take $x$ to be the list on the left intersection and $H=R$ on the right. Each of the separate programs can be followed by restriction using the left masks. Reverse the two sides to get the other direction. All these estimates are uniform in the sets and remain valid for dependent pairs.

\subsection{Generating arbitrary sets of slots}

\begin{lemma}\label{lem:gen}
For the fixed arrays there is a map $\phi:2^\Omega\to2^\Omega$ with
\[
                      \max_{I\subseteq\Omega}\delta(I,\phi(I))=o(nM\ell).
\]
\end{lemma}
\begin{proof}
We generate $I$ on the left, up to $o(nM)$ expected errors, by a bounded number of unions and intersections of whole-batch masks. The number of batches may depend on the test and $q$ only. Apply the same operations to the right masks. By~\eqref{eq:batch} and~\eqref{eq:inter} this gives a close pair. We now give the construction.

\paragraph{One vertex in specified pairs.}
Fix a vertex $v\in J_s$. Use the same random copy orderings across several batches. Suppose that at each time some pairs in the ordering of type $s$ are wanted. This choice may depend on the orderings. We want just vertex $v$ in both copies of each wanted pair and no other slots.

Choose two basic tags $\tau',\tau''$ in anchor mode whose edges have precisely $v$ in common across all types. Use different edges incident to $v$ in type $s$ and disjoint edges in each other type, possible by the cross degrees. Also, every vertex is avoided by at least two anchor tags, since we can vary the identifier of a tag avoiding it.

Form $h$ groups, each consisting of two halves of $h(h-1)$ batches apiece. Intersect the whole-batch left masks within each group, then take the union over groups. At each time and pair position make the following choices independently conditional on the orderings. A balanced list uses all the indicated tags equally often in uniformly shuffled order.
\begin{itemize}
\item For an unwanted pair use balanced lists of all $h$ tags in each half of every group.
\item For a wanted pair choose a uniform distinguished group. In its first half always use $\tau'$ and in its second always use $\tau''$. In each other group use balanced lists omitting just $\tau'$ in the first half and just $\tau''$ in the second.
\end{itemize}
In an individual first-half batch at a wanted pair the probability of $\tau'$ is $1/h$, and each other tag has probability $(1-1/h)/(h-1)=1/h$. The second half has the same uniform marginal. Hence each batch has the required law.

For the ideal tags, a copy in any type belongs to the same pair position throughout. In a nondistinguished group at least one anchor missing any given vertex occurs there. The distinguished group leaves precisely the two copies of $v$ requested at that position. These conclusions hold with arbitrary hidden fields. To pass to the actual selections, replace bad times temporarily by selections respecting the ideal tags. By~\eqref{eq:fixed} the expected total change over these batches is $o(nM)$, which also bounds the expected error after the set operations.

\paragraph{Separating the two copies.}
At time $i$ split the copies of $v$ wanted in $I$ into four parts of size at most $M/4$, allowing empty parts. Treat one part $P_i$ at a time. We couple two uniform orderings of the copies so that closing $P_i$ under the two pairings and intersecting the closures gives $P_i$ exactly.

Start with a uniform ordering. Let $X_i$ be the outside partners of elements of $P_i$. From the complement of $P_i\cup X_i$ choose a uniform set of size $|X_i|$ and swap it with $X_i$ by a uniform bijection. There are enough choices since $|X_i|\le |P_i|\le M/4$. Conditional on the positions and order of $P_i$, the procedure is equivariant under all permutations of the complement. Thus the second ordering is also uniform. The two sets of outside partners are disjoint.

Do this independently by time for type $s$, using fresh independent uniform orderings for other types. Apply the preceding construction to the pairs meeting $P_i$ in each ordering and intersect. Take unions over the four parts and the $r$ vertex names. This produces the asserted approximation of $I$.

Finally, replacing the resulting left set by $I$ costs $O(nM)$ bits for masks and $\ell$ bits per discrepancy in either direction. The expected total is $o(nM\ell)$ uniformly in $I$, since each constituent experiment has the prescribed marginal. Choose a realization separately for each $I$ and let $\phi(I)$ be the resulting right set.
\end{proof}

\subsection{Rounding to a permutation}

For arbitrary sets $I,J_1,J_2$ we have
\begin{align}
 \ell|J_1\triangle J_2|
 &\le \delta(I,J_1)+\delta(I,J_2)+2\Delta_R+O(nM),\label{eq:unique}\\
 \ell\big||I|-|J_1|\big|
 &\le \delta(I,J_1)+\Delta_L+\Delta_R+O(nM).\label{eq:size}
\end{align}
For the first inequality, give $R$ outside $J_1\setminus J_2$, then go from $R_{J_2}$ through $L_I$ to $R_{J_1}$, supplying masks as needed. The cost must be at least $K(R)$. Exchange $J_1,J_2$ and add. For the second, give one list literally, recover the other, and complete its array. Apply this in both directions.

It follows that $\phi$ preserves size, unions and intersections up to $o(nM)$ uniformly, measuring set errors by symmetric difference. For instance, $\phi(I_1\cap I_2)$ and $\phi(I_1)\cap\phi(I_2)$ are both close partners of $I_1\cap I_2$, so use~\eqref{eq:unique}. Applying these conclusions to $I$ and its complement gives preservation of complements, hence of symmetric differences.

We include the rounding argument. Identify sets with vectors over $\mathbb F_2$. For a coordinate function $f$ of $\phi$, let $\epsilon_f$ be the probability that
$f(X_1+X_2)\ne f(X_1)+f(X_2)$ for independent uniform vectors. Then $\sum_f\epsilon_f=o(nM)$, counting output coordinates with multiplicity. For $g_f=(-1)^f$ use normalized Walsh coefficients $\widehat g_f(D)=\E[g_f(X_1)(-1)^{D\cdot X_1}]$. Orthogonality and Parseval give
\[
 1-2\epsilon_f=\E g_f(X_1)g_f(X_2)g_f(X_1+X_2)
   =\sum_D\widehat g_f(D)^3\le\max_D\widehat g_f(D).
\]
Hence $f$ differs from some parity on at most an $\epsilon_f$ fraction of inputs. The vector $\psi$ of these parities satisfies the stronger bound
\[
                      \max_I|\phi(I)\triangle\psi(I)|=o(nM).
\]
Indeed for fixed $I$ any discrepancy forces an addition error at $(I,X_1)$ or a discrepancy at $X_1$ or $I+X_1$. Average and sum over coordinates.

Thus $\psi$ also preserves intersections up to $o(nM)$ uniformly. A parity with support $D$ of size at least two fails the intersection identity with probability at least $1/4$. Its error bit is the bilinear form
\[
                \sum_{i,j\in D,\ i\ne j}(X_1)_i(X_2)_j
                 \pmod 2.
\]
This is a nonzero functional of $X_2$ for at least half of $X_1$. Only $o(nM)$ output coordinates can use such parities. Testing the full set shows there are only $o(nM)$ empty parities. All other outputs read single input coordinates. Apply size preservation to the set of input coordinates missed by all single-coordinate reads. This set has size $o(nM)$, so we can keep one read per used input and redirect the remaining outputs to obtain a bijection $\pi$ from right to left with
\begin{equation}\label{eq:rounded}
                 \max_I|\phi(I)\triangle\pi^{-1}I|=o(nM).
\end{equation}

\subsection{Returning to a single request}

\begin{proposition}\label{prop:perm}
The fixed bijection $\pi$ satisfies
\begin{equation}\label{eq:single}
                       \E|\pi(B)\triangle A|=o(n)
\end{equation}
in the conditional experiment of~\eqref{eq:fixed}.
\end{proposition}
\begin{proof}
Combining~\eqref{eq:batch}, Lemma~\ref{lem:gen}, \eqref{eq:unique} and~\eqref{eq:rounded} gives
\[
                \E|\pi(B^\cup)\triangle A^\cup|=o(nM)
\]
uniformly over subfamilies of a batch. The left masks have expected excess $o(nM)$ by~\eqref{eq:excess}, still valid after fixing by~\eqref{eq:fixed}. The right masks do too, since the total incidences agree and the whole unions have nearly equal sizes.

Delete the excess incidences on both sides to make each family disjoint. This changes all union estimates by at most the number deleted. Now label each slot on the left by its experiment in the left family and by its experiment in the transported right family, using a null label for absence. Choose a random subfamily by independent fair bits. If the labels at a slot differ, its membership in the two unions differs with probability $1/2$, also when one label is null. Thus the expected number of differently labeled slots is $o(nM)$. Each contributes at most two to the sum of individual symmetric differences. Restoring the deletions costs $o(nM)$ in expectation. Divide by $M/2$ using equal individual marginals to get~\eqref{eq:single}.
\end{proof}

\section{From slots to permutations of time}\label{sec:rows}

We keep the realization and conditional law of~\eqref{eq:fixed}. First we show that almost all individual graph copies match canonically. We then use the random pairs to show that copies belonging to a single row nearly all travel together.

\subsection{Recognizing graph copies}

On bad times replace the left choices by choices respecting the ideal tags, completing any remaining fields arbitrarily. Write $A^*$ for this mask. Since $\E|A\triangle A^*|=o(n)$ we still have
\begin{equation}\label{eq:ideal}
                 \E|\pi^{-1}A^*\triangle B|=o(n).
\end{equation}

A graph copy consists of the $2g$ vertices at a given time, type and copy number. We claim that all but $o(nM)$ left graph copies go under $\pi^{-1}$ to a single right copy of the same type with every vertex name preserved. In any exceptional left copy there is an anchor edge whose endpoints fail to map to an allowed edge in one right copy. Otherwise connectedness puts the whole image in one copy, and Lemma~\ref{lem:rigid} applies.

Fix one such witness edge and its first endpoint in each exceptional copy. The probability of requesting that anchor in this copy is
\[
                         \frac{2}{M q g^2}.
\]
Conditional on this event, any fixed slot outside the copy has probability $O(1/M)$ of being selected in $A^*$. In the same time and type the partner is uniform among $M-1$ copies. Other types have independent copy pairs. At other times the ideal tags are independent. Each assertion only requires that the corresponding pair contain the copy in question.

In the right copy containing the image of the first endpoint, at most $2g$ slots could receive selections from other left copies. Except with conditional probability $O(1/M)$, none does. The transported selection there is then a singleton or a forbidden edge, whereas $B$ there is empty or an allowed edge. This gives a discrepancy. At most $2g$ witnesses can charge one right copy because their first endpoints have distinct images. Summing and using~\eqref{eq:ideal} proves the claim.

Keep the canonical identifications and complete them arbitrarily to a type-preserving bijection of graph copies, preserving vertex names everywhere. Continue to write $\pi$ for the resulting right-to-left map. Only $o(nM)$ left copies change their images under $\pi^{-1}$, and each is chosen with probability $2/M$. Thus~\eqref{eq:ideal} persists. This new bijection is still fixed before drawing the ideal tags.

\subsection{Recognizing rows}

Fix $s\in S$. Let $x_{bi}$ be the fraction of the $M$ left copies at time $i$ sent by $\pi^{-1}$ to right time $b$ in this type. The matrix is doubly stochastic. Let $Z_b^*$ count the selected left copies arriving at $b$ under this map. The right mask selects exactly two copies there, so
\begin{equation}\label{eq:count}
                        \sum_b\E|Z_b^*-2|=o(n)
\end{equation}
by~\eqref{eq:ideal}. For fixed $b$ the count is a sum over $i$ of independent hypergeometric counts, drawing two without replacement out of $M$ with marked proportion $x_{bi}$. In particular
\[
        \E Z_b^*=2,\qquad
        \Var Z_b^*=\frac{2(M-2)}{M-1}\sum_i x_{bi}(1-x_{bi}).
\]
The centered fourth moment is uniformly bounded. Each centered summand has magnitude at most two and the sum of variances is at most two. In the fourth power expansion only individual fourth moments and products of two variances survive, giving a bound of $4\cdot2+3\cdot2^2$. With $b$ now also uniform, H\"older's inequality gives
\[
 \E|Z_b^*-2|^2\le
       \big(\E|Z_b^*-2|\big)^{2/3}\big(\E|Z_b^*-2|^4\big)^{1/3}=o(1).
\]
It follows that
\[
           \sum_b(1-\max_i x_{bi})\le\sum_{b,i}x_{bi}(1-x_{bi})=o(n).
\]
Maxima above $1/2$ lie in distinct columns. Choose these and complete to a permutation $b\mapsto\rho_s b$. Then $\sum_b(1-x_{b,\rho_s b})=o(n)$, so the expected number of selected copies arriving from a time other than the one prescribed is $o(n)$.

By~\eqref{eq:ideal}, outside an expected $o(n)$ times $i$ the right edge at $(i,s)$ is the left edge at $(\rho_s i,s)$. Indeed the two arriving selections have the prescribed source row and their vertices agree with the right mask except for that many errors. Returning from $A^*$ to $A$ costs an additional expected $o(n)$ times. This gives the edge equality for the actual tables.

\subsection{Reading the words}

Take $i$ uniform independently of the experiment. The left edge at $(\rho_s i,s)$ is an anchor with probability at most $1/q+o(1)$. In data mode edge equality identifies entire records, so with probability at least $1-1/q-o(1)$ we have simultaneously
\begin{equation}\label{eq:shift}
                v_{ws}(i)=v_w(\rho_s i)\qquad(w\in \mathcal W_d).
\end{equation}
Here all labels come from the actual tables. For a word ending in $s$ use~\eqref{eq:shift} to strip the last letter. For a word $w$ ending in $s^{-1}$ apply~\eqref{eq:shift} at $\rho_s^{-1}i$ with index $w$, giving $v_w(i)=v_{ws}(\rho_s^{-1}i)$, with the last letters canceled. Intermediate points are uniform and independent of the experiment. Thus for $w\in\cD$,
\[
             \Pr\{v_w(i)\ne v_e(\rho(w)i)\}\le |w|/q+o(1).
\]
At a fixed point of $\rho(w)$ the two root labels coincide. At distinct points, accidental equality requires equal identifiers. The probability of nonfixity and such equality is at most $1/q+o(1)$ by independence of the ideal tags and~\eqref{eq:fixed}. The table at $i$ is legal except with probability $o(1)$. A union bound over $\cD$ now proves~\eqref{eq:goal}, since the failure of~\eqref{eq:test} depends only on $i$ for this fixed action.

\section{Computational consequences}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Suppose an algorithm halts exactly on inputs satisfying $\RS>c$. For the test associated to a machine, run in parallel the checks for absence of a legal table over $q$ and, when legal tables exist, the proposed algorithm over all indicated $q,M$. Every instance and threshold is effectively specified by finite tables.

If the machine halts, Lemma~\ref{lem:fill} and Proposition~\ref{prop:yes} show that no search succeeds. If it runs forever, take $q$ so large that the constant term in~\eqref{eq:goal} is below the gap $\gamma$. Either there is no legal table or some instance for this $q$ satisfies $\RS>c$. Otherwise the converse would give finite actions violating the gap. This would semidecide nonhalting, a contradiction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:degree}]
Given an approximation oracle, semidecide $\RS>c$ by waiting for a returned estimate minus the requested error to exceed $c$. Run the preceding nonhalting search alongside the original machine. Exactly one of them terminates.

Conversely, enumerate finite codes with both distortions strictly below target. The distortions are rational, and the sum rates can be approximated from above. Their infimum is $\RS$. Indeed take codes approaching the optimum with violations at most $\epsilon$ and concatenate with a small rational fraction $\lambda$ of literal transmission. For
\[
         \lambda>\max_{i=X,Y}\frac{\epsilon}{D_i+\epsilon}
\]
both distortions are strictly below target. Repetition realizes the time fractions, and $\lambda$ can tend to zero with $\epsilon$ since both targets are positive. Thus the strict comparison $\RS<t$ for rational $t$ is recursively enumerable. A halting oracle decides each such comparison, giving the required approximations by bisection.

Finally group $b$ independent source pairs into a single letter and average each distortion over its $b$ components. Regularity and rationality are preserved. The new minimum is $b\RS$. Running $b$ parallel codes gives one inequality and serializing a code for grouped letters gives the other, with both operations respecting closure. Dividing a one-bit approximation by $b$ gives error at most $1/b$.
\end{proof}

\end{document}